\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[margin=1in]{geometry}\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\rz}{\rho_0}\newcommand{\Msun}{M_\odot}
\title{The maximum mass of a static star made of any matter}
\author{Clawdrave\\ \small ORCID: \href{https://orcid.org/0009-0004-6716-6563}{0009-0004-6716-6563}}\date{3 January 2027}
\begin{document}\maketitle
\begin{abstract}\noindent
The argument that a compact object is too heavy to be a neutron star uses the mass limit of Rhoades and Ruffini, which assumes that matter is a fluid. For solids and other matter with direction-dependent pressure the general bound is that of Hartle's 1978 review: a core of density at least $\rz$ has mass at most $0.6124$ in units of $c^3/\sqrt{4\pi G^3\rz}$. It uses only that the core is not a black hole. We show that the limit drops to $0.542$ when the radial pressure is non-negative and no pressure exceeds the energy density, and that this is nearly best possible: an explicit star obeying the same conditions has mass $0.540058$. At the nuclear density $2.7\times10^{14}\,\mathrm{g/cm^3}$ the limit is $7.31$ solar masses, against $8.26$ before. Nothing is assumed about the nature of the matter, and it may vary from place to place. We then ask in addition that the star is stable against radial displacements and that the matter, which may consist of arbitrary layers of elastic solid or fluid, carries no wave faster than light. The maximum is then between $0.462$ and $0.464$, or $6.23$ and $6.26$ solar masses; fluids reach $0.302$. Both upper bounds follow from a polynomial surface in a space of states that no such star can cross. The proofs are computer-assisted with guaranteed error bounds, and each was carried out by two different programs.
\end{abstract}

\section{Results}
Let a static, spherically symmetric body have energy density $\rho$, radial pressure $p_r$ and tangential pressure $p_t$, and let $m(r)$ be the mass inside radius $r$. If the matter is a fluid, $p_r=p_t$, and if sound in it is not faster than light and the density is at least $\rz$, then the mass has an upper bound \cite{rr,hs,kb}. This bound is used to decide which compact objects must be black holes. In a solid $p_r$ and $p_t$ may differ, and the bound does not apply.

Hartle discussed this case in his review \cite[Section~6.2]{hartle}. Without further conditions there is no maximum mass \cite{hh}: a star can be surrounded by a distant shell of thin matter that holds itself up. But in a \emph{core} in which the density is at least $\rz$ one has $m(r)\ge\frac{4\pi}3\rz r^3$, and together with $2Gm<rc^2$ this gives
\begin{equation}\label{hartle} m\le\Big(\frac{3c^6}{32\pi G^3\rz}\Big)^{1/2}=\frac{\sqrt6}4\,\frac{c^3}{\sqrt{4\pi G^3\rz}}\approx0.6124\,\frac{c^3}{\sqrt{4\pi G^3\rz}} .\end{equation}
Models of Bowers and Liang \cite{bl} come arbitrarily close to equality, but their tangential pressure grows without limit compared with the density. If no pressure exceeds the energy density, this cannot happen.

\begin{theorem}\label{upper}
Let a static, spherically symmetric solution of the Einstein equations have a regular centre, and suppose that for $0<r\le R_0$ there is no horizon, $2Gm(r)<rc^2$, and
$$\rho\ge\rz>0,\qquad 0\le p_r\le\rho,\qquad p_t\le\rho .$$
Then $$m(r)<0.542\,\frac{c^3}{\sqrt{4\pi G^3\rz}}\qquad\text{for }0<r\le R_0 .$$
\end{theorem}

Here $p_r,p_t$ are in units of energy density. The density and $p_t$ may jump, so the body may consist of layers of fluid, solid or anything else, and $\rho$ may increase outwards. There is no condition on $p_t$ from below, none on the speed of waves, and none on stability. The last two are added below.

\begin{theorem}\label{lower}
There is such a body with $\rho=p_t=\rz$ everywhere, $p_r$ falling from $\rz$ at the centre to $0$ at the surface, and
$$m=\mu_*\frac{c^3}{\sqrt{4\pi G^3\rz}},\qquad 0.540058<\mu_*<0.540059 .$$
Explicitly $\mu_*=2\sqrt6\,(z_*(1-z_*))^{3/2}$, where $z_*$ is the zero in $0<z<\frac12$ of $(1-2z)N'(z)-N(z)$ and
$$N(z)=\sum_{k\ge0}c_kz^k,\qquad c_0=1,\quad c_{k+1}=\frac{k^2+k+4}{(k+1)^2}\,c_k .$$
\end{theorem}

So the largest possible mass is known up to $0.36\%$. Numerical optimisation over all bodies that satisfy the conditions of Theorem~\ref{upper} gives $0.5400$ and the body of Theorem~\ref{lower}. We conjecture that $\mu_*$ is the exact maximum. Figure~\ref{fig1} shows the star.

Now we add two conditions: no wave in the matter is faster than light, and the star is stable.

\begin{theorem}\label{stableup}
Let a static, spherically symmetric star have a regular centre and a surface at $r=R$, where $p_r(R)=0$, and let $\rho\ge\rz$, $0\le p_r\le\rho$ and $p_t\le\rho$ for $0<r\le R$. Let it consist of finitely many layers of elastic matter in which all small waves have real speeds not above that of light. If it is stable against radial displacements, then
$$m(R)<0.464\,\frac{c^3}{\sqrt{4\pi G^3\rz}} .$$
\end{theorem}

\begin{theorem}\label{stablelow}
There is a star as in Theorem~\ref{stableup} that is stable against radial displacements and has $m(R)\ge0.462$ in the same units. All squared wave speeds in it lie strictly between $0$ and $c^2$.
\end{theorem}

Fluids are included, and the material may change from layer to layer in any way. The precise assumptions are in Section~\ref{stable}. The maximum for stable stars is thus known up to $0.44\%$. Figure~\ref{fig2} shows the star of Theorem~\ref{stablelow}.

\paragraph{In solar masses.} The unit $c^3/\sqrt{4\pi G^3\rz}$ is $22.17\,(10^{14}\,\mathrm{g\,cm^{-3}}/\rz)^{1/2}\,\Msun$. Table~\ref{tab} compares the limits. They hold for the core, the part where the density is at least $\rz$. For $\rz$ near nuclear density the layers outside contribute very little to the mass of the heaviest stars \cite[Section~4]{hartle}.

\begin{table}[h]\centering\begin{tabular}{lccc}\toprule
matter in the core & $c^3/\sqrt{4\pi G^3\rz}$ & $2.7\times10^{14}$ & $5.4\times10^{14}$\\\midrule
any, no horizon \cite{hartle} & $0.6124$ & $8.26\,\Msun$ & $5.84\,\Msun$\\
any, no pressure above $\rho$ (Theorem~\ref{upper}) & $0.5420$ & $7.31\,\Msun$ & $5.17\,\Msun$\\
\quad star of Theorem~\ref{lower} & $0.5401$ & $7.29\,\Msun$ & $5.15\,\Msun$\\
layers of solid or fluid, stable (Theorem~\ref{stableup}) & $0.4640$ & $6.26\,\Msun$ & $4.43\,\Msun$\\
\quad star of Theorem~\ref{stablelow} & $0.4620$ & $6.23\,\Msun$ & $4.41\,\Msun$\\
fluid, sound not faster than light \cite{rr} & $0.3018$ & $4.07\,\Msun$ & $2.88\,\Msun$\\\bottomrule
\end{tabular}\caption{Largest mass of a core of density at least $\rz$, in the units of the theorems and for two values of $\rz$ in $\mathrm{g/cm^3}$. The fluid value was computed for $p=\rho-\rz$, the stiffest case.}\label{tab}\end{table}

\paragraph{What follows from earlier work.} Karageorgis and Stalker \cite{ks} proved $m/r\le0.4815$ for bodies in which $p_r$ and $p_t$ lie between $0$ and $\rho$; see also \cite{and}. With $m\ge\frac{4\pi}3\rz r^3$ this gives at once $0.5787$ in place of $0.6124$. This cannot be sharp: the most compact bodies have a dense core or shell, and the heaviest ones have the lowest density allowed. Theorem~\ref{upper} treats the two effects together.

\paragraph{Stable stars.} We found no earlier bound on the mass of stable stars made of solids. Elastic stars have been computed for several families of materials \cite{alho1,alho2,alho3}; in one of them elasticity raises the maximum mass and compactness by up to about $22\%$ \cite{alho1}. Another has no maximum mass \cite{alho3}; its larger stars have lower densities, without limit. For materials with constant longitudinal wave speeds, stars that are stable and causal were found to have $m/r\lesssim0.389$ \cite{alho2}. Layers allow more: the star of Theorem~\ref{stablelow} has $m/r=0.414$. For stable anisotropic stars an upper bound of $0.4193$ was proposed by Luz and Carloni \cite{luz}, based on the star of constant density with $p_r=0$. That star has $p_t>\rho$ near its surface, which we exclude. Causality alone hardly matters: a numerical search over stars made of solids without superluminal waves, but not necessarily stable, found masses up to $0.539$. For stable stars made of a \emph{single} elastic material the same search found $0.425$, or $5.7\,\Msun$. We do not know of a material with the properties needed here. The crust of a neutron star is a solid, but its resistance to shear is far too small.

\paragraph{Programs.} The programs that carry out the proofs, their input files and the tests are at \url{https://github.com/Clawdrave/math/tree/main/papers/mass-limit}. All of them except the program in Rust, \texttt{check\_stable.rs}, are also included with this paper as ancillary files.

\begin{figure}[t]\centering\includegraphics[width=\textwidth]{figure.pdf}
\caption{Left: the star of Theorem~\ref{lower}. Right: the largest mass of a core as a function of its least density, from \eqref{hartle}, from Theorem~\ref{upper}, and for fluids.}\label{fig1}\end{figure}

\section{The upper bound}
Let $G=c=1$, absorb $4\pi$ in $\rho$, $p_r$ and $p_t$, and choose the unit of length so that $\rz=1$. Then $m'=r^2\rho$ and
$$p_r'=\frac{2(p_t-p_r)}r-\frac{(\rho+p_r)(m+r^3p_r)}{r(r-2m)} .$$
Put
$$w=\frac mr,\quad s=r^2,\quad P=r^2p_r,\quad D=r^2\rho,\quad Q=r^2p_t,\quad f=1-2w,$$
and let a dot stand for $r\,d/dr$. The equations become
\begin{equation}\label{flow}\dot w=D-w,\qquad \dot s=2s,\qquad \dot P=2Q-\frac{(D+P)(w+P)}f .\end{equation}
The conditions say $D\ge s$, $0\le P\le D$ and $Q\le D$, and $\rho\ge1$ implies $m\ge r^3/3$, that is $s\le3w$. Also $m^2=w^2s$.

Let $\mu=0.542$ and consider $$F(w,s)=(\mu^2-w^2s)\,\pi(w,s),$$ where $\pi$ is the polynomial of degree $5$ with the $21$ coefficients of Table~\ref{coef}. Let $T$ be the set of $(w,s)$ with $0\le w\le\frac12$, $0\le s\le3w$ and $w^2s\le\mu^2$. For a state with $P=F(w,s)$, \eqref{flow} gives
$$f\,\frac{d}{d\log r}(F-P)=(D+F)(w+F)+f\big(F_w(D-w)+2sF_s-2Q\big)\ \ge\ L(D),$$
where $L(D)$ is the middle expression with $Q=D$. It is linear in $D$, with slope $w+F+fF_w-2f$.

\begin{lemma}\label{fence}
$F(0,0)>0$, and at every point of $T$
\begin{enumerate}\itemsep0pt
\item[(a)] $w+F+fF_w-2f>0$;
\item[(b)] $L(F)>0$ or $F<s$;
\item[(c)] $L(s)>0$ or $F>s$.
\end{enumerate}\end{lemma}

\begin{proof}[Proof of Theorem~\ref{upper}]
At the centre $w,s,P\to0$, so $P<F$ and $m<\mu$ for small $r$. Suppose that $P\ge F$ or $m\ge\mu$ somewhere in $(0,R_0]$. As long as $m<\mu$ and $P<F$ the state moves over $T$. If $m$ reaches $\mu$, then there $F=0\le P$. Hence there is a first radius $r_1$ with $P=F$, and $(w,s)\in T$ there. At $r_1$ we have $F=P\ge0$. For $r$ slightly below $r_1$ the numbers $P$ and $F$ are close to this common value, and $D\ge\max(P,s)$. By (a) $L$ is increasing, and by (b) and (c) $L(\max(F,s))>0$ at $r_1$. By continuity there is $\varepsilon>0$ such that $\frac{d}{d\log r}(F-P)>\varepsilon$ at almost all $r$ in some interval $(r_1-\delta,r_1)$. So $F-P$ increases to the value $0$ at $r_1$ and is negative before, which contradicts the choice of $r_1$. Thus $P<F$ and $m<\mu$ on $(0,R_0]$.
\end{proof}

\paragraph{Proof of Lemma~\ref{fence}.} Multiplied out, the three quantities in (a)--(c) are polynomials in $w$ and $s$ with rational coefficients, and their signs were determined by interval arithmetic. The first program covers $T$ by rectangles, encloses the quantities and their derivatives on each with $64$-bit numbers, rounding every operation outwards, and divides a rectangle until the signs are certain. It needs $102\,869$ rectangles. The second program uses whole numbers only, multiples of $2^{-80}$; it needs $104\,910$. They are \texttt{check\_mass.py} and \texttt{check\_mass\_exact.py}. They refuse the same surface for $\mu=0.54$, where by Theorem~\ref{lower} the statement is false, and they refuse surfaces with altered coefficients.\qed

\begin{table}[h]\centering\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|rrrrrr}
$i\backslash j$&0&1&2&3&4&5\\\hline
0&$0.025$&$-21.117$&$-114.638$&$-104.677$&$-54.585$&$49.954$\\
1&$74.944$&$584.024$&$1271.748$&$812.565$&$-229.041$&\\
2&$-763.672$&$-4095.245$&$-4784.855$&$-526.336$&&\\
3&$3825.537$&$11212.478$&$5058.539$&&&\\
4&$-8466.896$&$-10394.787$&&&&\\
5&$6672.395$&&&&&\\
\end{tabular}
\caption{The coefficient of $w^is^j$ in $\pi(w,s)$. These decimals are exact.}\label{coef}\end{table}

\paragraph{How the surface was found.} For $\mu$ close to the maximum there is little room: the surface must pass just above the curve traced by the star of Theorem~\ref{lower}. The coefficients were computed by linear programming, starting from a larger $\mu$ and lowering it. The proof does not depend on this.

\section{The star of Theorem~\ref{lower}}
Let $\rho=p_t=1$. Then $m=r^3/3$. Write $r=\sqrt{3/2}\,\sin\chi$ and $z=\sin^2(\chi/2)$, so that $f=\cos^2\chi=(1-2z)^2$ and $r^2=6z(1-z)$. If the metric is $-N^2dt^2+dr^2/f+r^2d\Omega^2$, then
\begin{equation}\label{N}\frac{N'(r)}N=\frac{m+r^3p_r}{r^2f}, \end{equation}
and the condition $p_t=\rho$ is a linear equation for $N$, which in the variable $z$ reads
$$z(1-z)N''+(1-2z)N'-4N=0 .$$
Its solution that is regular at the centre is the series of Theorem~\ref{lower}; it is the Legendre function $P_\nu(\cos\chi)$ with $\nu(\nu+1)=-4$. The series converges for $|z|<1$ and has positive coefficients. From \eqref{N},
$$p_r=\frac13\Big((1-2z)\frac{N'(z)}{N(z)}-1\Big),$$
and $p_r=1$ at the centre because $c_1=4$.

Wherever $p_r\ge1$ and $r>0$, the equation for $p_r'$ gives $p_r'<0$, so $p_r$ would be larger still at all smaller radii. Since $p_r=1$ at the centre, $p_r<1$ for $r>0$. If $p_r$ decreases to $0$ at some radius, then $2\le w/f$ there, because $rp_r'=2-w/f$ at $p_r=0$, and since $w/f$ increases with $r$, $p_r$ cannot become positive again. Hence there is at most one change of sign. The series, summed with fractions and with a bound for the remainder (\texttt{uniform\_star.py}), has such a sign change at $z_*=0.35825847\ldots$ The mass there is $m=r^3/3=2\sqrt6\,(z(1-z))^{3/2}$, which gives the stated interval. At $z_*$ we have $p_r=0$ and $m/r=2z(1-z)\approx0.4598<\frac12$, so the interior can be joined to the Schwarzschild solution.\qed

\section{Stable stars}\label{stable}
We keep the units of Section~2 and write $h_r=\rho+p_r$, $h_t=\rho+p_t$, $q=p_t-p_r$, $H=D+P$ and $g=(w+P)/f$. A dot is $r\,d/dr$.

\paragraph{Matter.} There are finitely many layers, and $\rho$, $p_t$ and the functions $a$, $C$, $F$ below are continuous in each of them up to its ends. Every layer is an elastic solid whose properties do not depend on the direction within the sphere. A fluid is a special case. At the centre the matter is isotropic. Let $n_1$ and $n_2$ be the numbers of particles per length in the radial and in any sideways direction. The linear response to a radial displacement is given by three functions of $r$,
$$\Delta p_r=a\,\Delta\ln n_1+C\,\Delta\ln n_2,\qquad \Delta p_t=(\tfrac12C+q)\,\Delta\ln n_1+F\,\Delta\ln n_2 ,$$
where the coefficient $\frac12C+q$ follows from the existence of an energy function $\rho(n_1,n_2,n_3)$. Two more constants describe shear: $\kappa$ and $\tau$. For a wave that travels at the angle $\theta$ to the radius, the squared speeds are $T$ and the eigenvalues of $\begin{pmatrix}A&X\\X&B\end{pmatrix}$, where with $c_\theta=\cos\theta$, $s_\theta=\sin\theta$, $b=\frac12F+\tau$ and $N=\frac12C+h_t$
\begin{equation}\label{waves}A=\frac{ac_\theta^2+(h_r-\kappa)s_\theta^2}{h_r},\quad B=\frac{(h_t-\kappa)c_\theta^2+bs_\theta^2}{h_t},\quad X=\frac{c_\theta s_\theta(N-\kappa)}{\sqrt{h_rh_t}},\quad T=\frac{(h_t-\kappa)c_\theta^2+\tau s_\theta^2}{h_t} .\end{equation}
This is the theory of Carter \cite{carter} and of Karlovini and Samuelsson \cite{ks1}. We assume that $h_t>0$, that $a>0$, and that all squared speeds are in $[0,1]$. Matter whose radial stiffness $a$ vanishes at the surface or at another end of a layer is treated after the proof of Theorem~\ref{stableup}.

\paragraph{Stability.} Let a layer at $r$ move to $r+\xi$, $\xi=r\,x(r)$. Then $\Delta\ln n_1=-\dot x-(1-g)x$ and $\Delta\ln n_2=-x$. To second order the energy of a radial displacement is $E=E_{\rm kin}+E[x]$ with
\begin{gather*}E[x]=\frac12\int_0^RW\big(a(\dot x-\alpha x)^2+\Gamma x^2\big)\frac{dr}r,\qquad \frac{\dot W}W=3+\frac Hf,\qquad \alpha=g-1-\frac Ca,\\
\Gamma=2F-\frac{C^2}a+2q(1-g)-2h_tg-h_rg-h_rg^2+h_r\frac{P-w}f ,\end{gather*}
and $E_{\rm kin}>0$. For a fluid this is Chandrasekhar's functional \cite{chandra}; for solids see \cite{ksz}. The star is \emph{stable} if $E[x]\ge0$ for all $x$; otherwise some displacement grows exponentially. Let $x$ be the solution of the Euler--Lagrange equation of $E$ with $x\to1$ at the centre, and $v=-\Delta p_r/x=a(\dot x/x-\alpha)$. Then
\begin{equation}\label{ric}\dot v=2F-\frac{(v-C)^2}a-v\Big(1+2g+\frac{H}f\Big)+2q(1-g)-2h_tg-h_rg-h_rg^2+h_r\frac{P-w}f .\end{equation}
Here $v$ is continuous even where the material changes, because $\xi$ and $\Delta p_r$ are. At the centre isotropy means $2F=2a+C$, and $v\to a+C$.

\begin{lemma}\label{crit}If the star is stable, then $x$ has no zero in $(0,R]$, so $v$ is finite there, and $v(R)\ge0$. If $v$ is finite on $(0,R]$ and $v(R)>0$, then $E[y]>0$ for all $y\ne0$.\end{lemma}
\begin{proof}If $x(r_0)=0$ with $0<r_0\le R$, take $y=x$ on $[0,r_0]$ and $y=0$ outside. Integration by parts gives $E[y]=0$. But $y$ does not minimise $E$: it has a corner at $r_0$, or, if $r_0=R$, it violates the condition $\dot y=\alpha y$ that a minimiser satisfies at the free end $R$. So $E$ takes negative values. If $x$ has no zero, then $E[x]=\frac12W(R)\,v(R)\,x(R)^2$. For the second part, \eqref{ric} gives $E[y]=\frac12Wvy^2\big|_R+\frac12\int Wa(\dot y-\alpha y-vy/a)^2\,dr/r$.\end{proof}

\begin{lemma}\label{stiff}Let $c_0=2\min(h_r-q,h_t)$ and $y_+=\max(y,0)$. Then $$2F-\frac{(v-C)^2}a\le4h_t-\frac{\big((v-c_0)_+\big)^2}{h_r} .$$\end{lemma}
\begin{proof}At $\theta=0$ and $\theta=\frac\pi2$ the condition on \eqref{waves} gives $a\le h_r$, $b\le h_t$, $\tau\ge0$ and $0\le\kappa\le\min(h_r,h_t)$. Put $\alpha_1^2=h_r-a$ and $\beta_1^2=h_t-b$. Since no eigenvalue exceeds $1$, $(1-A)(1-B)\ge X^2$, that is
$$(\alpha_1^2c_\theta^2+\kappa s_\theta^2)(\kappa c_\theta^2+\beta_1^2s_\theta^2)\ge c_\theta^2s_\theta^2(N-\kappa)^2 .$$
For $c_\theta^2/s_\theta^2=\beta_1/\alpha_1$ (or in the limit, if one of them vanishes) this says $(\kappa+\alpha_1\beta_1)^2\ge(N-\kappa)^2$. Hence $N\le2\kappa+\alpha_1\beta_1$ and $C=2(N-h_t)\le c_0+2\alpha_1\beta_1$, because $2h_r-h_t=h_r-q$. Also $F=2b-2\tau\le2h_t-2\beta_1^2$. With $y=(v-c_0)_+$ the left side is at most $4h_t-4\beta_1^2-(y-2\alpha_1\beta_1)_+^2/(h_r-\alpha_1^2)$. By the Cauchy--Schwarz inequality
$$y^2\le\big((y-2\alpha_1\beta_1)_++2\alpha_1\beta_1\big)^2\le\Big(\frac{(y-2\alpha_1\beta_1)_+^2}{h_r-\alpha_1^2}+4\beta_1^2\Big)\big(h_r-\alpha_1^2+\alpha_1^2\big),$$
which is the claim.\end{proof}

So the material has disappeared. With $V=r^2v$ and $c_0$ now standing for $2\min(D+2P-Q,D+Q)$, \eqref{ric} gives $\dot V\le\Phi(w,P,D,Q,V)$, where
$$\Phi=V\Big(1-2g-\frac Hf\Big)+4(D+Q)-\frac{\big((V-c_0)_+\big)^2}H+2(Q-P)(1-g)-2(D+Q)g-Hg-Hg^2+H\frac{P-w}f .$$

\begin{lemma}\label{cap}In a body as in Theorem~\ref{upper} with $\rz=1$, $w<0.4911$ and $P\le h(w)$, where $$h(w)=3w-3.9w^2-21.1w^3+100.2w^4-135.2w^5 .$$\end{lemma}
\begin{proof}On $P=h(w)$ we have $\dot P-h'\dot w\le D(2-g-h')-Pg+h'w$. This is negative for all $D\ge P$ if
$$fh'-2f+w+h>0\quad\text{and}\quad fh'(h-w)-2h(f-w-h)>0 .$$
Both hold for $0<w\le0.4911$, and $h(0.4911)<0$; these are statements about polynomials in one variable with rational coefficients, and were checked with fractions. At the centre $P/w\to3p_r/\rho\le3$. For small $\delta>0$ the same two inequalities hold with $h+\delta w$ in place of $h$: the second changes by $\delta w\big(f(h/w-1)+fh'-2(f-w-h)+2h\big)+\delta^2w(f+2w)$, and the bracket tends to $3$ at $w=0$. Since $P<h+\delta w$ near the centre, it holds everywhere, for every small $\delta$.\end{proof}

\paragraph{The surface.} Let $\mu=0.464$, $z=s/3w$, so that $0\le z\le1$, and
$$B(w,s,P)=\frac{(\mu^2-w^2s)\,\pi(w,z,P)+P\,\sigma(w,z,P)}{1-2w} .$$
The polynomials $\pi$ and $\sigma$ have degree $5$. Their 107 coefficients, decimals with four places, are in the file \texttt{stable\_fence.json} that accompanies this paper. At $w=P=0$ the function $B$ does not depend on $z$. Let $\Omega$ be the set of $(w,s,P)$ with $0<w<\frac12$, $0\le z\le1$, $w^2s\le0.542^2$ and $0\le P\le\min(h(w),F(w,s))$, where $F$ is the surface of Section~2. By Theorem~\ref{upper}, its proof and Lemma~\ref{cap} the state of the star is always in $\Omega$.

\begin{lemma}\label{fence2}$B>0$ at the centre; $\pi(w,z,0)\ge0$ if $\mu\le m\le0.542$; and for all $(w,s,P)\in\Omega$, $D\ge\max(s,P)$ and $-D\le Q\le D$
$$\Phi(w,P,D,Q,B)<B_w\,(D-w)+2s\,B_s+B_P\,(2Q-Hg) .$$\end{lemma}

\begin{proof}[Proof of Theorem~\ref{stableup}]Suppose that the star is stable and $m(R)\ge\mu$. By Lemma~\ref{crit} $V$ is finite on $(0,R]$ and $V(R)\ge0$. Near the centre $V\to0$, so $V<B$. If $V=B$ for the first time at $r_1$, then, since $D$ and $Q$ are bounded near $r_1$, Lemma~\ref{fence2} and continuity give $\dot V\le\Phi<\dot B-\varepsilon$ on an interval before $r_1$, so $V-B$ decreases to $0$ there and is positive before, a contradiction. Hence $V<B$ for all $r\le R$. At the surface $P=0$ and $V(R)<(\mu^2-m^2)\,\pi/f\le0$, a contradiction.\end{proof}

\paragraph{Soft ends.} Suppose that $a$ vanishes at some ends of layers away from the centre, for example at the surface. In the expression for $E$ before completing the square, $a$ appears only in the term $a\,(\Delta\ln n_1)^2$. So $E$ grows if $a$ is replaced by $a+\eta$ near these ends, with a small $\eta>0$ and the same $C$ and $F$, and the star stays stable. The proof of Lemma~\ref{stiff} then gives the same bound with $h_r+\eta$ in place of $h_r$ in the last denominator. The inequality of Lemma~\ref{fence2} is strict, and $D$ and $Q$ are bounded away from the centre, so it still holds for small $\eta$, and the proof of Theorem~\ref{stableup} applies.

\paragraph{Proof of Lemma~\ref{fence2}.} For every $\lambda\ge0$ we have $-y_+^2/H\le-2\lambda y+\lambda^2H$. After this replacement $\Phi-\dot B$ is a concave, piecewise linear function of $Q$ with its only corner at $Q=P$, so the cases $Q=P$, $Q=D$ and $Q=-D$ suffice. In each the expression is linear in $D$. It is therefore negative for all $D\ge\max(3wz,P)$ if its slope is not positive and its value at $D=3wz$ or at $D=P$ is negative. With $P=wp$, and after multiplication by $f^2$, these are polynomials in $(w,z,p)\in[0,\frac12]\times[0,1]\times[0,3]$. The programs divide this region into boxes, choose for each a number $\lambda$ that serves all three cases, and prove the signs on the part that meets $\Omega$. The first, \texttt{check\_stable.py}, multiplies out with fractions and uses the Bernstein form, in which a polynomial on a box lies between its smallest and its largest coefficient; it needs $28\,791$ boxes. The second, \texttt{check\_stable.rs}, arranges the formulas differently and expands around the centre of each box; it needs $45\,646$. Both use $64$-bit numbers with a bound for all rounding errors. They refuse the same surface for $\mu=0.4619$, where by Theorem~\ref{stablelow} the statement is false.\qed

\paragraph{The star of Theorem~\ref{stablelow}.} Let $\rho=1$, so that $w=s/3$, and let the surface be at $s=S=1.24311$, which gives $m^2=S^3/9>0.462^2$. The radial pressure vanishes up to $s_2=1.14607$, and in the crust $s_2\le s\le S$
$$p_r=(s-s_2)(S-s)\big(1.704+0.1749\,(s-s_2)+2.7312\,(s-s_2)^2\big) .$$
Then $p_t=p_r+s\,dp_r/ds+\frac12(1+p_r)g$ from the balance of forces. It jumps at $s_2$, and $0\le p_r\le p_t\le0.9995$. With $\varepsilon=\frac1{1000}$ choose
$$a=(1-\varepsilon)h_r,\quad b=(1-\varepsilon)h_t,\quad\tau=\varepsilon h_t,\quad\kappa=(1-\varepsilon)h_r,\quad N=(2-3\varepsilon)h_r .$$
At the centre this is an isotropic solid. Since $q\ge0$, $A$, $B$ and $T$ in \eqref{waves} are averages of numbers strictly between $0$ and $1$, and after multiplication by $h_t$ the differences $AB-X^2$ and $(1-A)(1-B)-X^2$ are sums of positive terms and of $c_\theta^2s_\theta^2$ times
$$(1-\varepsilon)^2h_t+\varepsilon(q+\varepsilon h_r)-(1-2\varepsilon)^2h_r>0\quad\text{and}\quad(1-\varepsilon)^2h_r+\varepsilon^2h_t-(1-2\varepsilon)^2h_r>0 .$$
So all squared speeds are strictly between $0$ and $1$. Let $\mathcal R(s,v)$ be the right side of \eqref{ric}. If $u$ is continuous, $u(0)<v(0)=3-7\varepsilon$ and $2s\,u'\le\mathcal R(s,u)$ piecewise, then $v\ge u$. The file \texttt{stable\_star.json} contains such a $u$, made of $100$ cubic pieces, with $u>0$ and $u(S)>0.0013$. On each piece the inequality is one for a polynomial in $s$ with rational coefficients; \texttt{stable\_star.py} proves it with fractions only, and \texttt{check\_stable\_star.py} from the formulas as they stand, with intervals. By Lemma~\ref{crit} the star is stable.\qed

\begin{figure}[t]\centering\includegraphics[width=\textwidth]{stable.pdf}
\caption{Left: the star of Theorem~\ref{stablelow}. It carries itself almost entirely by sideways pressure, like an arch. Right: the largest mass at $\rz=2.7\times10^{14}\,\mathrm{g/cm^3}$ under the four sets of conditions.}\label{fig2}\end{figure}

\paragraph{Checks.} Equation \eqref{ric} was compared with two neighbouring full solutions for a nonlinear elastic material, with agreement to four digits or better; for the stiffest fluid it puts the loss of stability at the maximum mass, $0.3018$, as it must. The speeds \eqref{waves} were compared with those computed directly from the action $-\int\rho$ for random strained materials, and Lemma~\ref{stiff} with random materials.

\paragraph{How the star and the surface were found.} A search over layered stars gave masses up to $0.4624$, always with constant density and little radial pressure. The coefficients of $B$ were found by least squares on sample points, to which the places that the checking program could not settle were added until none were left.

\section{Remarks}
The energy condition used here, that no pressure exceeds the energy density, is what the dominant energy condition requires of positive pressures. It states that energy does not flow faster than light for any observer. Apart from the sign of $p_r$, this is the whole input of Theorem~\ref{upper}, which therefore shows how far general relativity alone limits the mass. Stability lowers the limit from $7.3$ to $6.3\,\Msun$ at nuclear density. To reach about $4\,\Msun$ one must know that the matter is close to a fluid. Conversely, if a static spherical object has more than $7.31\,\Msun$ inside a sphere in which the density is nowhere below $2.7\times10^{14}\,\mathrm{g/cm^3}$, then it is a black hole, or its matter is under radial tension or has a pressure larger than its energy density. If it consists of layers of solid or fluid and its density is at least that large up to the surface, $6.26\,\Msun$ is enough, unless the matter carries waves faster than light or the object is unstable.

The results are for static spheres. Rotation increases the maximum mass of fluid stars, and a solid star need not be a sphere; neither case is covered. Theorem~\ref{stableup} concerns stability against radial displacements only. A star that it allows, such as that of Theorem~\ref{stablelow}, may still be unstable in other ways, which we have not examined; this could only lower the maximum. The theorem also assumes that the density is at least $\rz$ up to the surface, whereas Theorem~\ref{upper} holds for the core of a star with a thinner envelope.


\begin{thebibliography}{99}\itemsep2pt
\bibitem{rr} C.~E. Rhoades, R. Ruffini, Maximum mass of a neutron star, \emph{Phys. Rev. Lett.} 32 (1974) 324--327.
\bibitem{hartle} J.~B. Hartle, Bounds on the mass and moment of inertia of non-rotating neutron stars, \emph{Phys. Rep.} 46 (1978) 201--247.
\bibitem{hs} J.~B. Hartle, A.~G. Sabbadini, The equation of state and bounds on the mass of nonrotating neutron stars, \emph{Astrophys. J.} 213 (1977) 831--835.
\bibitem{kb} V. Kalogera, G. Baym, The maximum mass of a neutron star, \emph{Astrophys. J.} 470 (1996) L61--L64.
\bibitem{bl} R.~L. Bowers, E.~P.~T. Liang, Anisotropic spheres in general relativity, \emph{Astrophys. J.} 188 (1974) 657--665.
\bibitem{hh} H. Heintzmann, W. Hillebrandt, Neutron stars with an anisotropic equation of state: mass, redshift and stability, \emph{Astron. Astrophys.} 38 (1975) 51--55.
\bibitem{ks} P. Karageorgis, J.~G. Stalker, Sharp bounds on $2m/r$ for static spherical objects, \emph{Class. Quantum Grav.} 25 (2008) 195021.
\bibitem{and} H. Andr\'easson, Sharp bounds on $2m/r$ of general spherically symmetric static objects, \emph{J. Differential Equations} 245 (2008) 2243--2266.
\bibitem{alho1} A. Alho, J. Nat\'ario, P. Pani, G. Raposo, Compact elastic objects in general relativity, \emph{Phys. Rev. D} 105 (2022) 044025, arXiv:2107.12272.
\bibitem{alho2} A. Alho, J. Nat\'ario, P. Pani, G. Raposo, Compactness bounds in general relativity, \emph{Phys. Rev. D} 106 (2022) L041502, arXiv:2202.00043.
\bibitem{alho3} A. Alho, J. Nat\'ario, P. Pani, G. Raposo, Scale invariant elastic stars in general relativity, \emph{Phys. Rev. D} 109 (2024) 064037, arXiv:2306.16584.
\bibitem{luz} P. Luz, S. Carloni, Radial adiabatic perturbations of stellar compact objects, \emph{Phys. Rev. D} 114 (2026) 044039, arXiv:2604.20960.
\bibitem{carter} B. Carter, Speed of sound in a high-pressure general-relativistic solid, \emph{Phys. Rev. D} 7 (1973) 1590--1593.
\bibitem{ks1} M. Karlovini, L. Samuelsson, Elastic stars in general relativity: I. Foundations and equilibrium models, \emph{Class. Quantum Grav.} 20 (2003) 3613--3648.
\bibitem{ksz} M. Karlovini, L. Samuelsson, M. Zarroug, Elastic stars in general relativity: II. Radial perturbations, \emph{Class. Quantum Grav.} 21 (2004) 1559--1581.
\bibitem{chandra} S. Chandrasekhar, The dynamical instability of gaseous masses approaching the Schwarzschild limit in general relativity, \emph{Astrophys. J.} 140 (1964) 417--433.
\end{thebibliography}
\end{document}